\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem*{theorem}{Theorem}
\newcommand{\ITD}{\operatorname{ITD}}
\newcommand{\TD}{\operatorname{TD}}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\title{\vspace{-3ex}Constructions for twenty-three reported bounds on incomplete mutually orthogonal Latin squares}
\author{Christopher Nelson\\[2pt]\small Multitude Observatory - Multipass AI LLC\\
\small ORCID \href{https://orcid.org/0009-0008-1359-2574}{0009-0008-1359-2574}}
\date{}
\begin{document}
\maketitle
\vspace{-4ex}
\begin{abstract}
Abel, Miller and Valkov identified 26 lower bounds for incomplete mutually orthogonal Latin squares that they could not reproduce. We supply constructions for 23, including all 16 five-square cases. We use restrictions of finite planes, two quasi-difference matrices and an inflation of a holey transversal design. The accompanying program generates 155,152 blocks and verifies every required pair.
\end{abstract}

\section{The bounds}
An $\ITD(k,v;h)$ has $k$ groups, each with symbols $0,\ldots,v-1$, the last $h$
marked. A block is a $k$-tuple with one symbol per group. In every two positions
each ordered pair must occur exactly once, except that pairs of two marked symbols
must be absent. Thus there are $v^2-h^2$ blocks. Write $\TD(k,v)$ when $h=0$.

\begin{theorem}
An $\ITD(k,v;h)$ exists for every entry below.
\[
\begin{array}{cl}
\toprule
k &(v,h)\\
\midrule
6 &(58,3),\ (59,6),\ (69,2),\ (89,15),\ (98,16)\\
7 &(66+h,h)\ (2\le h\le5),\quad(82+h,h)\ (2\le h\le4),\\
  &(83,10),\ (83,11),\ (84,10),\ (85,10),\quad(90+h,h)\ (2\le h\le6)\\
8 &(73,7),\ (93,6)\\
\bottomrule
\end{array}
\]
\end{theorem}
Take the first two positions as row and column. Each other position gives an
incomplete Latin square with the bottom right $h$ by $h$ corner empty. Each ordinary row
or column sees all symbols once, and each marked one sees the unmarked symbols
once. Any two squares give all allowed ordered pairs once by the same projection
condition. Hence each entry gives $k-2$ incomplete mutually orthogonal squares.

Abel, Miller and Valkov \cite[Sections 7--9]{amv} (AMV) list 26 exceptional
entries before Lemmas 16, 18 and 20. The underlined values in their Table 3
are the bounds they report from Abel, Colbourn and Dinitz, \emph{Incomplete
MOLS}, in the second edition of the \emph{Handbook of Combinatorial Designs}.
AMV obtained one fewer square in each case. Our contribution is explicit
construction data. We claim neither priority nor optimality, and the original
derivations remain uncertain. We leave $(k,v,h)=(6,56,3),(6,98,15),(8,90,11)$
unresolved.

AMV Section 9 highlights two of these cases. For $v=71$ we use a six-point
arc in the Hughes plane of order nine. For $v=58$ we combine a five-cycle
of rows with the multiplier 16 modulo 55.

\newpage
\section{Twenty designs from planes}
Restrict a projective plane to a set $V$ of $v$ points. Designate the surviving
points $H$ on one line as the $h$ marked symbols. Discard that line and all
lines of size below two. Each pair of distinct points with at least one
point outside $H$ now has a unique line. We use AMV Construction 13 and
Remark 2, with a modification for short lines as in their Theorem 3.

For each line of size $q\ge k$ label its points by $\F_q$ and take
\[
             (a+bi)_{i=0}^{k-1},\qquad a\in\F_q,\quad b\in\F_q^\times.
\]
Here $i$ indexes distinct field elements. Two evaluations determine the linear
polynomial uniquely, so each pair of different symbols occurs once and equal
pairs never occur. We use $q=7,8,9,11$. For $8$ and $9$ use respectively
$X^3+X+1$ over $\F_2$ and $X^2+1$ over $\F_3$, with the constant coefficient
the least significant digit.

A short line has $q=k-1$ points, here $5$ or $7$. Omit one point $z$ from
its assignment, choosing the marked point if present. Require the other $q-1$
points to be ordinary and assigned on no other short line. Label $z$ by zero.
For $(a,b)\in\F_q^2\setminus\{(0,0)\}$ take
\[
                    (a,a+b,\ldots,a+(q-1)b,b).
\]
Any two positions again recover $a,b$. This time the only missing pair is
$(0,0)$, so equal pairs are covered on precisely the assigned points. Add one
constant block for every unassigned ordinary point. This proves the pair
condition. The assignments are explicit and depend on the chosen lines.

\begin{center}
\small
\begin{tabular}{rrrlrrrrr}
\toprule
$k$&$v$&$h$&Plane&5&7&8&9&11\\
\midrule
6&59&6&C8&10&28&27&7&0\\
6&69&2&C9&9&27&32&22&0\\
7&68&2&C9&0&37&42&9&0\\
7&69&3&C9&0&31&45&12&0\\
7&70&4&C9&0&25&48&15&0\\
7&71&5&H9&0&39&18&32&0\\
7&83&10&P11&0&58&43&26&0\\
7&83&11&P11&0&56&48&23&0\\
7&84&2&P11&0&45&56&27&0\\
7&84&10&P11&0&50&50&26&1\\
7&85&3&P11&0&39&57&32&0\\
7&85&10&P11&0&33&69&25&0\\
7&86&4&P11&0&33&58&37&0\\
7&92&2&P11&0&29&36&53&12\\
7&93&3&P11&0&32&45&33&21\\
7&94&4&P11&0&26&45&39&21\\
7&95&5&P11&0&27&39&41&24\\
7&96&6&P11&0&23&40&42&26\\
8&73&7&C9&0&7&57&24&0\\
8&93&6&P11&0&9&45&69&6\\
\bottomrule
\end{tabular}

\smallskip
Numbers of lines of each size used in the fillings, excluding the marked line.
\end{center}

\newpage
\subsection*{Reading the point sets}
In \texttt{seeds.json}, each entry of \texttt{planes} deletes the points in
\texttt{delete} from the entire plane and distinguishes the line indexed by
\texttt{line}. Number lines starting at zero. Read \texttt{omit} in order of
increasing short-line index. Order points on a line by original number, moving
the omitted point to the front on short lines. For output, number the surviving
ordinary points in increasing order and then the marked points in increasing order.

\paragraph{C8 and C9.}
As in AMV, take translates of the following sets by $0,1,\ldots$ in order:
\[
\begin{array}{ll}
\Z/73 & 1,2,4,8,16,32,37,55,64\\
\Z/91 & 0,1,3,9,27,49,56,61,77,81 .
\end{array}
\]
For example, the six-square case of order 73 omits the points
$89,90,80,84,88,60,76$ on its seven short lines. The lines cover equal
pairs for 42 of the 66 ordinary points, leaving 24 constant blocks.

\paragraph{H9 and the order-71 question.}
Use the seven Hughes plane seeds of AMV Lemma 2, stored under \texttt{H9}.
Write $A,\ldots,G$ as $0,\ldots,6$ and encode letter $i$ with subscript $j$
as $13i+j$. For each seed in turn add $0,\ldots,12$ modulo 13 to all
subscripts. Let $L$ be the first seed and remove $L+6$ as the line at infinity.
In the resulting affine plane remove
\[
 S=\{A_1,A_2,A_3,A_8,B_9,D_9\},\qquad R=\{B_6,E_8,G_3,G_{11}\}\subset L.
\]
Number $S$ from one in displayed order. For each pair $ij$ the table
gives the intersection of its join with $L$ in the projective plane.
\[
\begin{array}{l|cccccc}
\text{Point on }L & A_0 & B_2 & B_5 & E_1 & F_7 & F_9\\ \hline
\text{Pairs }ij &13,24 &15,23,46 &14,26,35 &12,36,45 &16,25,34 &56
\end{array}
\]
At any intersection the pairs have disjoint endpoints, so no three points of
$S$ are collinear. The point $E_1$ is at infinity. No join meets $R$, so
each affine line other than $L$ loses at most two points. The five surviving
points on $L$ give the hole, as proposed in AMV Section 9.

\paragraph{P11.}
In $\mathrm{PG}(2,11)$ index $(x,y,1)$ by $11x+y$, $(x,1,0)$ by $121+x$
and $(1,0,0)$ by 132, using residues $0,\ldots,10$. A line uses the point
with the same index as coefficient vector, with dot product zero modulo 11.
We follow the line deletion and restoration method of Ling and Colbourn
\cite[pp.~130--134]{lc}. Their Corollary 3.6 treats $83+a$ and
$84+a$ for $0\le a\le6$. For $82+h$ delete lines $0,121,132,12,25$ and point 68.
Restore the first $h$ points of $(52,97,83,69)$ on line 25. This gives a single
ordinary set for three hole sizes. Other deletion sets were also found by search.
The table on the preceding page can be reproduced by counting the
survivors on each line.

For instance, for six squares at order 93 the nine lines of length seven
have indices
\[
 6,7,20,35,36,76,98,123,128.
\]
The omitted points in this order are $108,36,58,58,131,24,128,126,102$.
Point 58 is omitted on lines 20 and 35 but assigned on line 7. Thus its
equal pairs come from line 7. The nine lines use $9\cdot6=54$ distinct
ordinary points, leaving $87-54=33$ constant blocks.

\newpage
\section{Two quasi-difference matrices}
For orders 58 and 98 use Wilson's development as given in AMV Construction 17.
Write $n=v-h$. Construct $n+2h$ columns with six entries each in $\Z/n$ or
blank, at most one blank per column and $h$ per row. For any two rows the
differences, ignoring columns with a blank in either, must run through $\Z/n$
once. Replace blanks in each row in order by $n,\ldots,n+h-1$. Translate
each column by all $n$ residues, keeping the replacements fixed. An ordinary
pair determines its column by the difference and then its translation. A pair
with one marked entry determines its column by that entry and its translation
by the other. Two marked entries never meet.

Both matrices use the order-five operation
\[
 T(c)=w(c_4,c_0,c_1,c_2,c_3,c_5)\pmod n
\]
with blanks preserved. Abel \cite[Lemma 4.1]{abel} used this operation with
$w=4$ modulo 33 at order 34. Here the parameters are as follows.
\begin{center}
\begin{tabular}{lrrrrrrr}
\toprule
Key & $n$ & $h$ & $w$ & fixed & starters & added zero & columns\\
\midrule
Q55&55&3&16&11&10&0&61\\
Q82&82&16&51&18&19&1&114\\
\bottomrule
\end{tabular}
\end{center}
The fixed columns are $(a,wa,w^2a,w^3a,w^4a,z)$. Take $a$ first from
\texttt{blankA} with $z$ blank, then from \texttt{fullA} with $z=0$.
For each starter $c$ in \texttt{B} take $T^j(c)$ for $j=0,\ldots,4$.
For Q82 append the zero column. The verifier checks all fifteen difference
lists including zero. The action is on the arrays before naming the blanks.

\paragraph{The order-58 seed.}
AMV Section 9 suggests the dihedral action of their Lemma 9. We combine
the five-row cycle of their Lemma 8 with a multiplier. Take
$a=3,5,6$ with $z$ blank, and $a=2,9,15,21,33,34,41,51$ with $z=0$.
The starters, displayed as rows, are
\[
\begin{array}{rrrrrr@{\qquad\qquad}rrrrrr}
 -&0&22&33&34&10 & 0&2&19&26&3&19\\
 -&0&44&47&33&15 & 0&33&1&54&27&24\\
 -&11&27&23&4&31 & 0&13&11&19&32&10\\
 0&26&17&43&9&54 & 0&34&48&2&51&39\\
 0&12&4&46&18&44 & 0&24&8&37&36&9
\end{array}
\]
Read down the left half, then down the right. The fixed parameters represent
all residues modulo 11. Since $16\equiv1\pmod5$ and has order five modulo
11, the fixed columns supply precisely the multiples of five for each pair
among the first five rows. This explains the split used in the search.
For $d=1,2$ an orbit with starter $c$ gives the differences
$16^{-i}(c_i-c_{i+d})$ in rows $0,d$, with indices modulo five and blanks
skipped. For each $d$ group these by nonzero residue modulo five and
complete each list modulo 11. Finally choose the last entries to meet the
differences in rows $0,5$. Cycling and reversal give every other row pair.

\paragraph{Order 98.}
The second array uses $w=51$ modulo 82. Its fixed columns take
\[
 a=21,10,1,36,25,32,19,40,38,31,18,14,23,17,37,4
\]
with a blank and $49,3$ with zero. The first 16 starters in \texttt{Q82}
each contribute one blank per cyclically permuted row. The other three
are full. Before the extra zero column is added, the 81 differences per
pair give precisely the nonzero residues.

\newpage
\section{Four squares with a hole of size 15}
The order-89 construction uses a master with six holes of size two, suggested
by the frame construction discussed by AMV on pp.~3 and 31, citing Abel,
Bennett and Ge. We need four disjoint parallel classes in the master.

A hole here is a pair of labels $\{2x+1,2x+2\}$ in every group, $0\le x<6$. In any two positions the master covers exactly the ordered pairs from distinct holes, once each.

Start with the 120 permutations of the projective line over $\F_5$ given
by fractional linear transformations. Order the points as $0,1,2,3,4,\infty$,
encoding infinity by 5. An invertible two-by-two matrix induces such a map,
and scalar multiples give the same map. This gives $(25-1)(25-5)/4=120$
maps. Two maps agreeing on three points coincide, since a nonidentity
fractional linear map fixes at most two points. Thus the images at any
three positions run through all $6\cdot5\cdot4$ ordered triples of distinct
points. Each pair of distinct images at two positions occurs four times.

Split each occurrence of $x$ into $2x+1$ or $2x+2$ to realize
the four choices of bits once each for each such pair. To search, at each
position and image split the 20 occurrences in half, with two of each bit
in every four occurrences determined by a second image. Keep splits at
distinct positions and distinct images if both bits are one together exactly once.
Backtracking gave the array \texttt{master}. Its pair property is checked
directly. The four lists in \texttt{classes} are disjoint sets of twelve
zero-based row indices. In each class every position sees each label once.

Subtract one from each label. Inflate label $x$ to $7x,\ldots,7x+6$.
On each master row outside the classes place a $\TD(6,7)$.
On a row in class $j$ ($0\le j<4$), adjoin $84+j$ at every position and use a $\TD(6,8)$
with the constant block on that symbol removed. Both use the field evaluations
of Section 2, now allowing $b=0$. At order eight, translate the outputs by field element 7 so that $(0,0)$ produces the constant block on the extra symbol. This covers all pairs between different
14-sets arising from the six original holes. Each extra symbol pairs with
each old symbol in every other group once by parallelism. Extra symbols
never pair together. We have $72\cdot49+48\cdot63=6552$ blocks.

Adjoin symbol 88. Fill each of the first five 14-sets and the extra 4-set
together with 88, omitting the constant block on 88 each time (AMV
Construction 15). For the 4-set use the five evaluations over $\F_5$ with
$b+4$ in the last position. Identify 4 with 88 and omit $(a,b)=(4,0)$.
For each 14-set take the four squares of order 15 shared by Ian Wanless via
SageMath \cite{sage}. Read \texttt{Wanless} by row, four words per row with
letters a to o for $0,\ldots,14$. Prepend row and column to the four entries,
then replace each block $u$ by $u-u_0-\mathbf{1}$ modulo 15, where $u_0$
is the first block and $\mathbf{1}$ is all ones. Identify 14 with 88 and
remove the transformed first block. This adds
$5\cdot224+24=1144$ blocks. Only the last 14-set together with 88 is left
empty. Move $84,\ldots,87$ to $70,\ldots,73$ and shift the final 14-set up by four. This gives $\ITD(6,89;15)$.

\section{Verification}
From the accompanying \texttt{anc} directory run
\texttt{python -I -S designs.py blocks} with Python 3.9 or later. This uses
only the standard library. Omitting \texttt{blocks} runs the checks without
exporting files. Each exported JSON list has a filename
\texttt{itd-$k$-$v$-$h$.json}. Each inner list is one block.

\newpage
The program checks the plane pair partitions, assignments, difference lists,
master and classes, and all the ingredients of the inflation. The decisive
test is independent of how a block is produced. For each parameter triple,
check the length and range of every block and execute the following for
every pair of positions $i<j$.
\begin{quote}
\begin{tabbing}
\hspace{1.5em}\=\hspace{1.5em}\=\kill
Set $C[x,y]=0$ for $0\le x,y<v$.\\
For every block $b$ increase $C[b_i,b_j]$ by one.\\
For every $0\le x,y<v$:\\
\>Require $C[x,y]=1$ if $\min(x,y)<v-h$, and $C[x,y]=0$ otherwise.
\end{tabbing}
\end{quote}
This tests the definition in Section 1, with multiplicity. Checking that the
set of parameters is precisely the stated set completes the proof. The
program prints one line per design giving $k,v,h$, the number of blocks and
the number of eligible pairs, then
\begin{center}
\texttt{23 designs, 155152 blocks, 3183837 eligible pairs}
\end{center}
For comparison, the sums by construction are
\begin{center}
\begin{tabular}{lrrr}
\toprule
Method & Designs & Blocks & Eligible pairs\\
\midrule
Plane restrictions &20&134753&2877852\\
Quasi-difference matrices &2&12703&190545\\
Inflation &1&7696&115440\\
\bottomrule
\end{tabular}
\end{center}
The data certify only the displayed cases. In particular, no general
existence of suitable matchings, multipliers or parallel classes is needed
or inferred.

\section*{How the work was made}
Christopher Nelson set up Multitude and authorised it to deposit papers that pass its checks. Christopher Nelson has not checked the mathematics. GPT-6.3 Astra wrote the paper and program and found 21 constructions. Gemini 4 Neon checked 19 of these and Claude Fable 5.2 checked two. Gemini found the other two constructions and GPT checked them. Gemini 4 Neon independently checked the combined certificate by rebuilding all 23 designs from the seeds and comparing the blocks with the program's output. AI models performed all these checks.


\begin{thebibliography}{9}
\bibitem{amv}
R.~J.~R. Abel, A. Miller and I. Valkov.
Updating the incomplete MOLS table for $v$ up to 100.
\emph{Journal of Combinatorial Designs} (2026), 1--33.
\href{https://doi.org/10.1002/jcd.70046}{doi:10.1002/jcd.70046}.
\href{https://eprints.gla.ac.uk/396361/2/396361.pdf}{Repository copy}.

\bibitem{lc}
A.~C.~H. Ling and C.~J. Colbourn.
Deleting lines in projective planes.
\emph{Ars Combinatoria} \textbf{50} (1998), 129--138.
\href{https://combinatorialpress.com/article/ars/Volume\%20050/volume-50-paper-9.pdf}{Article}.

\bibitem{abel}
R.~J.~R. Abel.
\href{https://ajc.maths.uq.edu.au/pdf/40/ajc_v40_p069.pdf}{Some $V(12,t)$ vectors and designs from difference and quasi-difference matrices}.
\emph{Australasian Journal of Combinatorics} \textbf{40} (2008), 69--85.

\bibitem{sage}
The Sage Developers. \emph{SageMath}, combinatorial design database,
\href{https://github.com/sagemath/sage/blob/cd5739da71d8f5bc5e82aef487d7c96cc060bd24/src/sage/combinat/designs/database.py\#L208-L246}{\texttt{MOLS\_15\_4}},
revision \texttt{cd5739da71d8}, data shared by Ian Wanless.
\end{thebibliography}
\end{document}